\documentclass[11pt,a4paper]{article}
\usepackage[margin=26.4mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Full throughput in two-hop relay networks},
 pdfauthor={Mack Grenfell},pdfcreator={Mack Grenfell with OpenAI Codex},
 pdfsubject={Developed and written by OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={MSC 2020 94A24, degrees of freedom, Gaussian networks, rank},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.7ex plus -.6ex minus -.2ex}
  {1.3ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.2ex plus -.5ex minus -.2ex}
  {1ex plus .2ex}{\normalfont\normalsize\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ent}{\mathsf H}
\newcommand{\eps}{\varepsilon}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Full throughput in two-hop relay networks\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
When can every source in a two-hop Gaussian network send one degree of
freedom per antenna to its own destination? For balanced networks with
constant real or complex gains, we give a criterion for each fixed pair of
hop matrices. Both must be invertible. The first hop and the inverse
second hop must have equal ranks after every finite replication of the
ports with rational mixing on each link. The converse allows arbitrary
strictly causal relay functions. For algebraic gains the criterion reduces
to a finite test over the rationals. For scalar links it compares the
polynomial identities of normalized gains on each connected component.
The proof uses the simultaneous encoding lemma of Grenfell~\cite{G}.\par
\endgroup
\section{The rank criterion}\label{intro}
User $i$ has $m_i$ antennas at each end of its connection. Relay $r$ has
$n_r$ receive and $n_r$ transmit antennas. All dimensions are positive,
the index sets are finite, and $\sum_i m_i=\sum_r n_r=M$. Over
$\F=\R$ or $\C$, put $V=\bigoplus_i V_i$, $W=\bigoplus_r W_r$ with
$V_i=\F^{m_i}$ and $W_r=\F^{n_r}$. In each use the observations are
\[
 S=HX+Z,\qquad Y=GR+Z',\qquad H:V\to W,\quad G:W\to V .
\]
The matrices are fixed and known. Source $i$ encodes only its own
message in $X_i$, and destination $i$ decodes from $Y_i$. The messages
are independent. Full-duplex relay $r$ computes $R_r$ from its own
observations $S_r$ in earlier uses. There are no other links or cooperation.
The joint noise is nonsingular Gaussian in real coordinates, i.i.d.\ across uses and independent of the messages. Each transmitting node has average
power at most $P$. Divide rates by $s(P)=\tfrac12(\dim_{\R}\F)\log_2 P$.
Full throughput means limiting sum degrees of freedom $M$.

For positive copy counts $a_i,b_r$ and arbitrary $C_{ri}\in\Q^{b_r\times a_i}$,
define for any $A:V\to W$
\begin{equation}\label{copies}
 A[C]=(C_{ri}\otimes A_{ri})_{r,i}:
       \bigoplus_i V_i^{a_i}\longrightarrow \bigoplus_r W_r^{b_r}.
\end{equation}
The same scalar weight acts on the whole link block between two copies.

\begin{theorem}\label{main}
Full throughput holds if and only if $H$ and $G$ are invertible and,
with $B=G^{-1}$,
\begin{equation}\label{rank}
             \rk_{\F}H[C]=\rk_{\F}B[C]\qquad\text{for every }C.
\end{equation}
Equivalently, under these conditions the limiting region is
$\prod_i[0,m_i]$.
\end{theorem}

\noindent Individual blocks may be rectangular, singular or zero. The numbers
of users and relays may differ. The copy counts in \eqref{rank} are unbounded.
\vfill
\noindent{\footnotesize\color{slate}
\textit{MSC 2020}\enspace 94A24\hfill Preprint\par
\smallskip\noindent
Developed and written by OpenAI Codex under Mack Grenfell's direction.
This work has had AI checks only. It has had no human mathematical review or peer review.\par}
\newpage

\subsection{What the test detects}
For two scalar users and two scalar relays with all entries nonzero and
both hops invertible, write
\[
 a=\frac{H_{11}H_{22}}{H_{12}H_{21}},\qquad
 b=\frac{G_{11}G_{22}}{G_{12}G_{21}} .
\]
Both users get one degree precisely when $a,b$ are both transcendental
or are roots of the same irreducible polynomial over $\Q$
(Section~\ref{scalar}). Thus $\sqrt2$ and $-\sqrt2$ work. For $2$ and
$3$ even one copy suffices to see failure. Inversion preserves the
cross ratio in dimension two. Setting $C_{22}=1/2$ and the other three
weights to one makes $H[C]$ singular and $B[C]$ invertible, although
the ranks of all corresponding unweighted submatrices agree.

For algebraic entries, Section~\ref{finite} gives a terminating test by
rational linear algebra and a polynomial identity check. The input must
specify the gains exactly in a common number field. In general, failure
of \eqref{rank} has a finite witness, but we give no general search
bound. Failure of the criterion implies a strict loss for that network.
The theorem neither evaluates the smaller sum nor gives a uniform gap
or a finite-power estimate.

\subsection{Earlier work}
Shomorony and Avestimehr introduced aligned network diagonalization,
matching the first hop to the inverse second hop. They proved full
degrees of freedom for almost all fully connected constant real scalar
networks \cite[Theorem~2]{AND}. Their Theorem~3 concerns time-varying
matrix channels. In Section~V they also note that the argument extends
to almost all constant gains in fully connected multiple-antenna networks.
For arbitrary scalar topologies they gave a matching
criterion for almost all gains on the present edges
\cite[Theorem~2 and Definition~6]{cut}. Their Corollaries~2 and~3
give inverse-support restrictions over finite fields and an exact
binary criterion. Our question concerns each prescribed real or complex
assignment, including exceptional coefficients.

Sun, Krishnamurthy and Jafar proved a rank-mismatch bound for two users
and two relays and used clustering for larger networks
\cite[Theorem~1 and Section~4.4]{SKJ}. To see the relation, group users
in $I$ and relays in $J$ and write $m(I)=\sum_{i\in I}m_i$,
$n(J)=\sum_{r\in J}n_r$. For invertible $G$, application of $G$
identifies $\ker G_{I^c,J^c}$ with $\ker B_{J,I}$, extending vectors by
zeros. Hence
\[
 \rk G_{I^c,J^c}=M-n(J)-m(I)+\rk B_{J,I}.
\]
In this balanced setting the mismatch in their bound becomes
$\rk H_{J,I}-\rk B_{J,I}$. Their bound already charges its absolute
value in degrees of freedom in their model. The issue here is the
additional freedom to mix copies separately on every link.

Yuan, Sun and Jafar \cite[Definition~2 and Theorem~9]{YSJ} replicate
users with independently weighted interference blocks to bound linear
degrees of freedom in single-hop networks. Here the test compares two
hops for every rational choice of weights. Its necessity allows
arbitrary strictly causal relay functions.

Stotz and B\"olcskei give a discrete entropy formula for scalar
interference channels under their hypotheses \cite[Theorem~3]{SB}.
Anand and Kumar lift discrete superposition codes to Gaussian networks
\cite[Theorems~3.4 and~5.2]{AK}. Shomorony and Avestimehr prove a
finite-reading-precision reduction \cite[Theorem~3]{noise}.
We use Grenfell's preprint \cite[Lemma~2 and its proof]{G}
to simulate the joint noisy law exactly with a cost uniform in blocklength.
The random projections in Section~\ref{simulation} adapt the
finite-alphabet construction of \cite[Section~5]{G}. The scalar proof
in Section~\ref{scalar} adapts the spanning-forest normalization and
entropy comparisons of \cite[Section~9]{G} to a pair of matrices.

\subsection{Proof plan}
The converse needs more than a bound on the entropy of one observation.
We will count linear images of arbitrary tuples of words drawn from a
single finite set. Section~\ref{simulation} supplies the simulation
that makes these counts possible. Section~\ref{suff} constructs codes
by transferring linear constraints from $H$ to $B$. Sections~\ref{model}--\ref{private}
prove necessity. A relay may see a quotient accessible to just one
source. On that quotient even a bijection of signal sets need not
respect addition. We isolate these quotients and recover the remaining
ranks from sums involving two distinct relay indices.

\section{From noisy codes to exact protocols and back}\label{simulation}
Use independent uniform messages in a physical code of length $T$,
Borel encoding and decoding rules, and vanishing average probability
of error. The expected squared norm at a node, averaged over the block,
is at most $P$. Independent coding coins, if used, are independent of
the noise. Let
$\mathcal C(P)$ be the closed capacity region in bits per use. Write
$\beta=\dim_{\R}\F$ and use binary logarithms and Shannon entropy $\ent$.

In a finite deterministic protocol remove the noises and the power
constraint. Start with independent finite variables $\mathsf M_i$ of arbitrary
laws at the sources. For round $t$, let $U_t=(S_t,Y_t)=(HX_t,GR_t)$.
Relays still use only their own strictly past observations. Set
\[
          D_t=\max_c\ent(U_{c,t}),\qquad D=\sum_{t=1}^T D_t ,
\]
where $c$ ranges over scalar output coordinates, counting one complex
coordinate as one scalar. Finite input supports give finite transcripts.

\begin{theorem}[Causal simulation for two hops]\label{causal}
As $P\to\infty$, $\mathcal C(P)/s(P)$ has Hausdorff limit
\begin{equation}\label{boxes}
 \mathcal D=\overline{\{0\}\ \cup\
 \bigcup_{\text{finite protocols},\ D>0}
 \ \prod_i\left[0,\frac{I(\mathsf M_i;Y_i^T)}{D}\right]} .
\end{equation}
There is no restriction on the number of rounds in the union.
\end{theorem}

Each ratio is at most $m_i$ by subadditivity. Thus $\mathcal D$ is
compact and downward closed. Full sum is equivalent to containing
$(m_i)_i$, hence to being the whole box. 

\subsection{The preprint input and the correction of small errors}
We use the following precise form of simultaneous encoding from
\cite[Lemma~2, p.~2, and Section~3, pp.~3--4]{G}. For a finite list of
real linear forms $L$ and any $\eps>0$, at every sufficiently large
integer $h$ there is one finite-valued Borel function
$f_h:[0,2^h]\to\R$, applied coordinatewise, with both properties
\begin{align}
 \#\{L(f_h(x)):\lfloor L(x)\rfloor=j\}&\le 2^{\eps h}
                       &&(j\in\Z),\label{within}\\
 L(f_h(x))=L(f_h(x'))\quad &\Longrightarrow\quad
 |\lfloor L(x)\rfloor-\lfloor L(x')\rfloor|\le C_\eps .
 \label{diam}
\end{align}
All variables lie in the indicated cube. Pad forms of different arities
by zeros. The constant depends on the list and accuracy, uniformly in $h$.

The statement of the cited lemma bounds the \emph{number} of compatible
bins. We need their \emph{diameter}. In \cite[Section~3, (4)]{G} a
collision with integer bin difference $a$ requires a particular event
depending only on $a$ and the dilation. Beyond a fixed cutoff $L_0$
the proof bounds its probability by $2^{-b'}$ with $b'>0$ fixed.
The $\lceil 2h/b'\rceil$ independent dilations exclude all such
differences simultaneously by a union bound over $O(2^h)$ integers.
The final scalar combination is injective on output tuples for each
form. Thus the construction gives \eqref{diam} with $C_\eps=L_0$.
This is the only input we require from that preprint.

\begin{lemma}\label{peel}
Let $g$ be a globally Lipschitz probability density on $\R^d$ with
finite second moment. For arbitrary laws $\nu_k$ supported in the
balls about zero of radii $\delta_k=2^{-(2d+5)k}$, $k\ge1$, there
are weights $p_k$ and, when $p_k>0$, densities $b_k$ with
\[
 g=\sum_k p_k(\nu_k*b_k),\qquad \sum_k p_k=1,\qquad
                   \sum_k k p_k\le C_g .
\]
\end{lemma}
\begin{proof}
Set $r_0=g$ and recursively take
\[
 a_k(x)=\inf_{\|h\|\le\delta_k}r_{k-1}(x+h),\qquad
 r_k=r_{k-1}-\nu_k*a_k .
\]
At $x-y$ the infimum can use $h=y$ for every $y$ in the support of
$\nu_k$. Thus $0\le r_k\le r_{k-1}$, and the Lipschitz constants are
at most $2^k\operatorname{Lip}(g)$. Also
$r_k(x)\le2\delta_k\,2^{k-1}\operatorname{Lip}(g)$ since the two
shifts together have length at most $2\delta_k$. Integrate inside
the ball of radius $2^k$ and use the second moment of $g$ outside.
This gives $\int r_k=O_g(2^{-2k})$. With $p_k=\int a_k$ and
$b_k=a_k/p_k$ for positive weights, telescoping gives the identity
and the bound on the mean by summing the tails $\int r_k$.
\end{proof}

\subsection{Simulating one use}
Work in real coordinates and denote the joint map $(X,R)\mapsto(HX,GR)$
by $A$ in this subsection. Write $d$ for the real output dimension.
Use the rows of $A$ in \eqref{within}--\eqref{diam}. We may include
any fixed finite list of extra forms on one or more copies of the
inputs. No terminal observes these additional forms.

Set $n=\lceil\tfrac12\log P\rceil$ and $L_*=2^n$. For each precision
index $k$ take an integer $h_k\ge0$ of order $O_\eps(1+k)$ with
$\sqrt d(C_\eps+2)2^{-h_k}\le\delta_k$. For a given physical input $x$,
draw a vector $u$ of independent uniforms on $[0,L_*)$ and split
\[
               x+u=L_*J+v,\qquad J\text{ integral},\quad
                         v\in[0,L_*)^{\dim x}.
\]
For each fixed $x$, $v$ is uniform on the cube. With $n$ sufficiently
large use $w=f_{n+h_k}(2^{h_k}v)$. From each scalar of $Aw$ choose the
least compatible bin of the corresponding row of $2^{h_k}Av$ and
divide by $2^{h_k}$. Denote the result by $F_k(v)$. By \eqref{diam},
\[
                         \|F_k(v)-Av\|\le\delta_k .
\]
The tables have finite domain. The joint error therefore has a law
$\nu_k$ independent of $x$.

The actual exact transmission is $w+\lambda J$ with one real multiplier.
For each row the pair of contributions before multiplication has
countable range. Each two distinct pairs rule out at most one
$\lambda$, so one choice separates all pairs, even over all $k$ and
listed forms. In complex coordinates combine the two real input parts
into one symbol. Each observer recovers its own rows of $Aw$ and $AJ$
by countable Borel lookups. Given the common seed it can compute its
components of
\[
               F_k(v)+L_*AJ-Au=Ax+F_k(v)-Av .
\]

Apply Lemma~\ref{peel} to the joint Gaussian density $g$ and these laws.
Draw $k$ with probabilities $p_k$ before drawing $u$, and add, given
$k$, one independent vector of density $b_k$ shared across observations.
All random choices belong to the seed. Let $\mathcal F_{t-1}$ contain
the messages, original coding coins and earlier seeds. Compute the
physical input $x_t$ from the reconstructed past before using the fresh
seed. Then for the reconstructed observation $\bar U_t$,
\[
 \mathcal L(\bar U_t-Ax_t\mid\mathcal F_{t-1})
                =\sum_k p_k(\nu_k*b_k)=g
\]
as densities. This conditioning leaves the current dither random.
Induction gives the exact joint law of the physical experiment for
the entire block, even for discontinuous relay functions.

\subsection{Fixing the seed}\label{freeze}
Fixing all coins and seeds to $\omega$ leaves a deterministic exact
protocol on the finite message set. The physical observations can be
reconstructed locally from the exact ones and fixed constants. Let
$\ent_\omega$ refer to randomness of the messages alone. Each real form
on the encoded remainders at time $t$ has at most
\begin{equation}\label{range}
             2^{(1+\eps)(n+h_{k_t})+O(1)}
\end{equation}
values, by \eqref{within} and the $O(2^{n+h_{k_t}})$ bins meeting the
range on the cube. This bound applies also to arbitrary combinations of
slots in each listed form. For a physical output coordinate, adding the
quotient contribution gives
\begin{equation}\label{cost}
 D_t(\omega)\le\beta(1+\eps)(n+h_{k_t})+O(1)+\ent_\omega(J_t).
\end{equation}
Here $J_t$ is the entire quotient vector. Bound it once even for complex
outputs.

Before fixing the seed, $|J_{j,t}|\le |x_{j,t}|/L_*+1$ and $L_*^2\ge P$.
The exact law and average powers give $\sum_t\E\|J_t\|^2=O(T)$.
Adding independent uniform noise on a centred unit cube converts each
integer entropy to differential entropy. The Gaussian maximum entropy
bound and Jensen's inequality over $t$ give
$\sum_t\E_\omega\ent_\omega(J_t)\le\sum_t\ent(J_t)=O(T)$.
Consequently
\begin{equation}\label{extra}
       \E_\omega\sum_{t=1}^T \big(h_{k_t}+\ent_\omega(J_t)\big)
                             \le C_\eps T ,
\end{equation}
by Lemma~\ref{peel}. Constants here may depend on the listed forms but
are independent of the code, $T$ and sufficiently large $P$.

If the sum of destination error probabilities is $e=o(1)$, Markov's
inequality gives a seed with sum of conditional errors at most $\sqrt e$
and the sum in \eqref{extra} at most $3C_\eps T$. Thus
$D\le T((1+\eps)s(P)+O_\eps(1))$. By Fano's inequality for rates $\rho_i$,
\begin{equation}\label{fano}
       (1-\sqrt e)T\rho_i-1\le I_\omega(\mathsf M_i;Y_i^T).
\end{equation}
If $D=0$ the right side vanishes. Otherwise divide by $T s(P)$ and
use the bound $m_i$ on the box endpoints. Taking reliable codes, then
large $P$, then $\eps\downarrow0$, proves the outer inclusion in
Theorem~\ref{causal} up to vanishing distance by downward closure.

\subsection{Running a finite protocol over noise}
Fix a protocol with $D>0$ and $\eta>0$. Run $k=\lceil(\log P)^2\rceil$
independent copies using
\[
 l_t=\left\lceil\frac{k(D_t+2\eta)}{s(P)}\right\rceil
\]
channel uses for round $t$. Let $B_0\ge1$ bound all node input norms
in the protocol, with bounded default actions on impossible histories.
Each node sends in use $a$ of this round
\[
              \frac{\sqrt P}{k B_0}\sum_{b=1}^k\theta_{t,a,b}x_{t,b},
\]
where $x_{t,b}$ is its protocol input using estimated past observations.
Use common weights at all nodes, sampled independently across indices
uniformly on the unit ball of $\F$. Power holds pointwise.

In the ideal execution each scalar output word has a typical set of
size at most $2^{k(D_t+\eta)}$ and probability tending to one. Fix a
true typical word and a different competitor. Condition on all weights
in one use except one where their symbols differ. The probability that
the unscaled sums differ by at most $2k^2B_0/\sqrt P$ is bounded by
$Ck^{2\beta}2^{-s(P)}$ by interval length or disk area, using the fixed
positive minimum gap of the finite alphabet. Singleton alphabets need
no comparison. Independence across uses and a union bound over rivals
give probability at most
\[
    2^{k(D_t+\eta)-l_t(s(P)-O(\log k))}\le 2^{-k\eta/2}
\]
for large $P$. With probability tending to one every noise scalar has
norm at most $k$, by the second moment bound over $O(k)$ uses. Search
for a unique typical word within that tolerance in every scaled use.
Until the first error the inputs agree with the ideal ones. A union
bound on ideal failures over finitely many rounds and coordinates
therefore suffices. Averaging fixes deterministic weights with joint
transcript error $o(1)$.

Reset all nodes between repetitions of this simulation. Each repetition
defines one use of a memoryless channel with finite input letters
$(\mathsf M_i)^{[k]}$ and estimated transcript arrays $\widehat Y_i$. Fano on
the fixed protocol alphabet bounds the conditional entropy of the
ideal array given its estimate by $o(k)$. Hence
\[
 I((\mathsf M_i)^{[k]};\widehat Y_i)\ge k I(\mathsf M_i;Y_i^T)-o(k).
\]
Use independent random outer codebooks, with letters drawn independently
from the respective product laws. For fixed transmitted indices, averaging
over the other books gives the memoryless marginal channel at each
destination. A competing word in its own book is independent of the
output. Joint typicality decoding thus attains every strictly smaller
positive rate per repetition, using one random word for a zero rate.
Summing expected errors fixes books working for all users. This outer
step gives arbitrarily small error at each fixed sufficiently large $P$.

Divide by $s(P)\sum_t l_t$ and let $P\to\infty$. Since $s(P)/k\to0$,
the denominator per copy tends to $D+2T\eta$. Let $\eta\downarrow0$.
Each box is approached at every sufficiently large power. A finite net
from the union approximates its compact closure, proving the remaining
Hausdorff inclusion and Theorem~\ref{causal}.

\section{Achievability by transfer of linear constraints}\label{suff}
Assume invertibility and \eqref{rank}. We will make the relay outputs
equal to $B$ applied to separate transformed user symbols. The second
hop then undoes $B$. The issue is to retain enough independent rational
coordinates at every user with the same transformations at the relays.

\subsection{Two linear algebra facts}
Given a finite list of scalars in $\F$ and $\eps>0$, there are nonzero
finite-dimensional rational spaces $T\subseteq T^+\subset\F$ such that
$T^+$ contains every listed multiple of $T$ and
$\dim_\Q T^+\le(1+\eps)\dim_\Q T$. Indeed the spans of monomials of
degree at most $j$, including one, have at most polynomial dimension
growth. Some consecutive pair has the required ratio. We can increase
both dimensions by the same arbitrary integer factor, taking direct
sums of scalar multiples with multipliers linearly independent over the
countable field generated by all fixed data and bases.

Apply this to entries of $H$. Put $t=\dim_\Q T$,
$\mathcal X_i=T^{m_i}$ and $\mathcal S_r=(T^+)^{n_r}$. For $A=H,B$
consider all rational-linear maps $g_i:\mathcal X_i\to V_i$ and
$f_r:\mathcal S_r\to W_r$ satisfying
\begin{equation}\label{constraints}
        A_{ri}g_i(x)=f_r(H_{ri}x)\qquad (x\in\mathcal X_i).
\end{equation}
Their families form a finite-dimensional $\F$-space by operations on
their values.

\begin{lemma}\label{transfer}
For each rational subspace $J\subseteq\mathcal X_i$ the $\F$-span of
all $g_i(J)$ has the same dimension for $H$ and $B$. This dimension
is at least $\dim_\Q J/t$.
\end{lemma}
\begin{proof}
Use as unknown columns the values of the $g_j$ on rational bases.
At each $r$ take a basis of all rational relations among $H_{rj}x$ for
these basis vectors. The vectors $A_{rj}g_j(x)$ must respect exactly
these constraints to define a map on the incoming span, which then
extends to $\mathcal S_r$. The resulting system on columns is $A[C]$
with coefficients independent of $A$. Zero copy counts here and below
can be padded by zero rows or columns, subtracting the known free
dimension for added columns.

For a basis $z_1,\ldots,z_k$ of $J$, take $k$ independent copies of
this system. The image under $\sum_{p=1}^k g_i^{(p)}(z_p)$ is the
desired span by linearity over $\F$. Its dimension is the difference
of nullities before and after requiring this sum to vanish. The new
equation acts by the same rational row on the copy indices of each
antenna at $i$. Parametrize its kernel by a rational basis on those
indices. The substituted system is again of the form $A[C']$ with
common coefficients. Thus \eqref{rank} preserves both nullities.
The case $J=0$ is immediate.

For $H$ the inclusions solve \eqref{constraints}. An $e$-dimensional
$\F$-subspace injects into $e$ suitable coordinate positions, so its
intersection with $\mathcal X_i$ has rational dimension at most $et$.
Apply this to the span containing $J$.
\end{proof}

The next lemma is a bounded-defect version of a matrix space criterion
from noncommutative rank theory. See \cite{IQS} for the general context.
\begin{lemma}\label{stack}
Let $\mathcal L$ be a rational space of maps $\Q^a\to\Q^b$. Suppose
$\dim\mathcal L(U)\ge\dim U$ for all rational subspaces $U$, where
$\mathcal L(U)$ is the span of their images under all maps in $\mathcal L$. For each $n$ an $n\times n$
array of maps in $\mathcal L$ has kernel dimension at most $a^2$ for
a suitable choice of blocks. Finitely many such choices can be made
simultaneously when the spaces are given by linear parametrizations
with the same list of rational parameters per block.
\end{lemma}
\begin{proof}
The inequality extends to $\C$. Otherwise maximize
$\dim U-\dim\mathcal L(U)$ there, extending the maps by scalars.
The dimension formula and
$\mathcal L(U\cap U')\subseteq\mathcal L(U)\cap\mathcal L(U')$
show that sums of maximizers are maximizers. The unique largest
maximizer is fixed by every automorphism of $\C$ over $\Q$. Its reduced
row echelon basis is rational. Indeed a nonrational algebraic element
can be moved to a conjugate, and a transcendental element can be
translated in a transcendence basis, extending the maps to algebraic
closures. A positive maximum would therefore contradict the hypothesis.

Take all $p$ parameters of the array algebraically independent, using
a separate list in each block. If the kernel has dimension $k$, take
a vector $x$ in it with $k$ further independent transcendental
coefficients in a basis over the parameter field. The parameters and
$x$ together have transcendence degree $p+k$, since they recover these
coefficients. If the $n$ blocks of $x$ span dimension $e$, their entries
alone have transcendence degree at most $ae+ne$ by choosing $e$ blocks
and expansion coefficients. Over the field of these entries the kernel
equations impose at least $ne$ independent linear conditions on the
parameters. Each block row has image $\mathcal L(\spn\{x_j\})$ of
dimension at least $e$ as its parameters vary. Thus
\[
                  p+k\le ae+ne+p-ne,\qquad k\le a^2 .
\]
Choose a nonzero minor witnessing each required lower rank bound.
Their product is a nonzero polynomial, so some rational specialization
works simultaneously.
\end{proof}

\subsection{A simultaneous transmission scheme}
Choose a basis $(g_{i,\ell},f_{r,\ell})_\ell$ of solution families of
\eqref{constraints} for $A=B$. Apply the monomial construction again,
now to all coordinates of the $g_{i,\ell}$ on the chosen bases. Denote
the resulting spaces by $L_0\subseteq L_0^+$ with dimensions $l$ and
at most $(1+\eps)l$. Make $l/t$ large and put $q=\lfloor l/t\rfloor$.
Use common parameters for all users in the maps on $\mathcal X_i^q$
\begin{equation}\label{gmap}
   (x_j)_{j=1}^q\longmapsto \sum_{j,\ell}w_{j,\ell}g_{i,\ell}(x_j),
                   \qquad w_{j,\ell}\in L_0 .
\end{equation}
\noindent Their values lie in $(L_0^+)^{m_i}$.

For a rational subspace $U$ of the domain let $J$ span its slot
projections. Then $\dim_\Q U\le q\dim_\Q J$. A basis of the $\F$-span
of all $g_{i,\ell}(J)$ can be chosen from individual images of vectors
in actual slot projections. Turn on only the corresponding parameter
in \eqref{gmap} and vary it in $L_0$. The rational span of the images
of $U$ contains one copy of $L_0$ along each such basis vector. These
copies are independent by $\F$-linear independence. Lemma~\ref{transfer}
therefore bounds the rational dimension below by
$l\dim_\Q J/t\ge\dim_\Q U$.

By Lemma~\ref{stack}, an $n\times n$ array of \eqref{gmap} has, for
every user simultaneously, rational kernel dimension at most
$c_i=(qt m_i)^2$. Fix the array and take independent uniform digits
in $\{0,\ldots,D_0-1\}$ in rational bases of all $nq$ slots of all users.
The following two steps form one batch.

\topic{First hop}
All users combine their $nq$ vectors with the same scalar coefficients,
linearly independent over the countable field generated by the fixed
bases and channel data. Each relay can separate its $nq$ individual
sums in $\mathcal S_r$ by independence. In each scalar coordinate
their combined entropy is at most
\[
                    nq(1+\eps)t\log D_0+O(1).
\]
Indeed in a rational basis of $T^+$ each coordinate of a sum has fixed
denominator and numerator of size $O(D_0)$.

\topic{Second hop}
Each relay applies the same array with $f_{r,\ell}$ replacing
$g_{i,\ell}$ to its separated sums. For each input slot the identity
\[
  f_{r,\ell}\Big(\sum_i H_{ri}x_i\Big)
       =\sum_i B_{ri}g_{i,\ell}(x_i)
\]
follows from rational linearity and \eqref{constraints}. Weighting and
adding shows that the relay vector in each output block is $B$ applied
to the corresponding user outputs of \eqref{gmap}. Combine the $n$
blocks with new common scalar coefficients independent over the field
enlarged by the array and all basis values. Since $GB=I$, each
destination separates its own stacked output. Its scalar cost is at
most $n(1+\eps)l\log D_0+O(1)$ by the same denominator bound in $L_0^+$.
Its information about the message digits is at least
$(nqt m_i-c_i)\log D_0$. Condition on all digits outside a maximal
independent set of rational columns of its stacked map. The remaining
digits are recovered injectively.

Launch $s$ independent batches in $s+1$ rounds, relays forwarding
the preceding batch with idle symbols at the ends. Since $qt\le l$,
\eqref{boxes} gives, on taking $D_0\to\infty$ with all spaces and
the array fixed, simultaneous lower bounds
\[
              \frac{s}{s+1}\,\frac{nqt m_i-c_i}{n(1+\eps)l}.
\]
Choose $\eps$ small, then $l/t$ large, then $n$ large for those fixed
spaces, and finally $s,D_0$ large. The bounds approach $m_i$. This
proves sufficiency.

\newpage
\section{Finite sets from codes at full throughput}\label{model}
For necessity, take reliable codes approaching full sum at powers
tending to infinity. In the simulation we may require
\eqref{range} for any fixed finite list of linear forms. Put
$N=T s(P)$ and take $\eps\downarrow0$ sufficiently slowly that the
precision thresholds hold and $C_\eps T=o(N)$ in \eqref{extra}. Use
the seeds selected in Section~\ref{freeze}. In the resulting protocols
write $X,S,R,Y$ for \emph{whole sequences} of exact transmissions and
observations. Thus $S=HX$, $Y=GR$, and $R_r$ is a deterministic function
of $S_r$. All spatial maps act separately at each time.

Include each scalar of $X,S,R,Y$ in the list, by realification on
the exact inputs $(X,R)$. By \eqref{range} and \eqref{extra} every such
scalar sequence has entropy at most $N+o(N)$. The message variables
remain independent. By \eqref{fano} and the individual bounds,
$I(\mathsf M_i;Y_i)\ge m_iN-o(N)$ for all $i$. Independence and the chain rule
give
\[
 MN-o(N)\le\sum_i I(\mathsf M_i;Y_i)\le I((\mathsf M_i)_i;Y)\le\ent(Y).
\]
Indeed conditioning on earlier independent messages can only increase
each information term. Keeping independent rows gives
$\ent(Y)\le\rk(G)(N+o(N))$ and
$\ent(Y)\le\ent(S)\le\rk(H)(N+o(N))$. Both hops are invertible.

Write $B=G^{-1}$, so $R=BY$. Since other sources are independent and
relays have no other inputs, $\mathsf M_i\to X_i\to Y_i$ is a Markov chain.
Data processing gives
$I(X_i;Y_i)\ge m_iN-o(N)$. Combining this with the scalar bounds gives
\begin{equation}\label{pairent}
 \ent(U)=m_iN+o(N) \qquad \big(U=X_i,\ Y_i\ \text{or}\ (X_i,Y_i)\big).
\end{equation}
The joint pair $(X,Y)$ has entropy
$MN+o(N)$ because the $X_i$ are independent and $Y$ is determined by
$X$. Invertibility gives the same entropy for $S$ and $R$. The scalar
bounds at each relay and $R_r$ being determined by $S_r$ imply
\[
 \ent(U)=n_rN+o(N) \qquad \big(U=S_r,\ R_r\ \text{or}\ (S_r,R_r)\big).
\]

Let $P_i$ and $\pi_r$ be the coordinate projections on $V$ and $W$,
viewed as endomorphisms, and define
\[
 Q_r^A=A^{-1}\pi_r A\quad(A=H,B).
\]
On pairs use $P_i$ on both entries and $Q_r=(Q_r^H,Q_r^B)$. Each
family sums to the identity and its distinct members have zero product.
Write superscripts $H,B$ for first and second projections of sets or
components of paired maps.

\begin{lemma}[Finite model]\label{modellemma}
Prescribe finitely many $\F$-linear maps $F$ on finite direct sums
$V^a$, on either side. There are scales $L\to\infty$ and sets $E$ of
sequence pairs $(X,Y)$ with the following properties.
\begin{enumerate}
\item $|E|=L^{M+o(1)}$, $|P_iE|=L^{m_i+o(1)}$ and
$|Q_rE|=L^{n_r+o(1)}$. In each of these sets every fibre over either
entry has size at most $L^{o(1)}$.
\item For each prescribed map on side $A$,
\[
                  |F((E^A)^a)|\le L^{\rk F+o(1)}.
\]
Every fibre of the corresponding map from $E^a$ to this image has
size at most $L^{aM-\rk F+o(1)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Before the simulation include the real rows of every requested probe
on $a$ copies of $X$, or on $a$ copies of $GR$ for the second side.
Include all original coordinate rows. These are fixed forms, padded by
zeros as needed. They use the same scalar encoder at each time across
all slots. The preliminary proof of invertibility uses only original
coordinates. We may run the argument again after choosing maps that
depend on the inverses.

For each fixed experiment approximate the finite law of
$(X,Y,J^T)$ on its support by a rational law. Here $J^T$ is the whole
integer quotient transcript. Take a joint type class of length $u$,
a sufficiently large multiple of the denominator, and project to the
pair to obtain $E$. Set $L=2^{uN}$. For any coordinatewise function
the type class maps onto its entire image type class. Permutations
of positions act transitively there and give equal fibre sizes. The
multinomial formula counts an image of entropy $h$ by
$2^{u(h+o(N))}$, choosing the approximation and then $u$ after the
experiment for the finitely many counts. Apply this to \eqref{pairent}
and the other entropies above. The $Q_r$ pair is isomorphic on each
side to the corresponding $(S_r,R_r)$ pair. Ratios of counts give
the first assertion.

For the second assertion, words in a Cartesian power need have no
prescribed joint type. Lift each word separately to a joint type word.
By \eqref{extra}, $\ent_\omega(J^T)=o(N)$, so there are only
$2^{o(uN)}$ choices for all $a$ quotient words together. Fix them.
Their contribution to every linear form is fixed. At each time the
same frozen precision is used in all $u$ positions and all slots.
Bound \eqref{range} holds on the whole cube, hence for each scalar
output of $F$ the log count, including quotients, is at most
\[
 o(uN)+u\beta\sum_{t=1}^T\big((1+\eps)(n+h_{k_t})+O(1)\big)
                                      =uN+o(uN).
\]
Keep $\rk F$ independent rows over $\F$. To bound a fibre, complete
these rows to an injection by $aM-\rk F$ original scalar coordinates.
Each costs at most one power of $L$ up to $L^{o(1)}$. Lifting the
recovered entries to pairs costs only $L^{o(1)}$ by part~1.
\end{proof}

Say a set has \emph{exponent} $d$ if its cardinality is $L^{d+o(1)}$.
A subset is called dense here if it has the same exponent as its
ambient set. Its relative density may tend to zero. On every dense
subset of $E^a$ the image under a prescribed map on either side has
exponent exactly its rank, by the fibre bound. We fix one test $C$.
All the maps below, including projections in fixed bases of quotients
and complementary coordinate rows, can be listed in advance from
$H,B,C$. The sets may depend on this test.

\section{Recombining user and relay coordinates}\label{recombine}
Consider a fixed finite tree whose leaves are independent variables
in a dense subset $E'\subseteq E$. Each internal vertex combines its
children by one of
\[
           (z_i)_i\longmapsto\sum_iP_i z_i,\qquad
           (z_s)_s\longmapsto\sum_sQ_s z_s .
\]
Project the root by $Q_r$, giving a sum $\sum_\ell T_\ell z_\ell$
with one product of projections per leaf.

\begin{lemma}\label{tree}
For a dense set of leaf tuples every internal value lies in $E'$.
For each subset $I$ of leaves,
\begin{equation}\label{equal}
 d_H(I):=\dim_\F\sum_{\ell\in I}\im T_\ell^H
       =\dim_\F\sum_{\ell\in I}\im T_\ell^B=:d_B(I).
\end{equation}
On a dense set of $I$-tuples their paired partial sums have exponent
at most this common dimension.
\end{lemma}
\begin{proof}
Form nested sets $E'=E_0\supseteq E_1\supseteq\cdots$ up to tree
depth. At each step, for each of the $p$ projections $P_i,Q_s$, say
$D$, discard from $E_{h-1}$ all points in fibres smaller than
$|E_{h-1}|/(2p|DE_{h-1}|)$. At most half the points in total are
lost. A surviving point has at least $L^{M-a-o(1)}$ preimages of its
projection in the preceding set if the one-sided rank is $a$.

Choose a root from the last set. Choose each child in the preceding
set with its designated projection equal to that of the parent. Repeat
down the tree. The children recombine to their parent, so distinct
choices give distinct leaf tuples. The outgoing ranks at each split
sum to $M$. For $k$ leaves the exponent is therefore
$M+\sum_{\rm edges}(M-a)=kM$.

Fix the leaves outside $I$ at a value retaining a dense set of
$I$-tuples by averaging. Their partial sums belong to a translate of
$Q_rE'$. The two entries have exponents $d_H(I),d_B(I)$ by
Lemma~\ref{modellemma}, and the translate has fibres of size at most
$L^{o(1)}$ over either entry. Thus the exponents agree with each other
and with the paired exponent.
\end{proof}

A single split by $P_i$ gives equality of the ranks of any concatenation
of blocks within a row of $H$ and $B$, since
$A Q_r^A P_i=\pi_r A P_i$. To obtain the weighted tests we must pass
from sums on dense subsets to sums with independent arguments.

\subsection{A counting lemma for restricted sums}
We use the following elementary graph argument in an abelian group.
\begin{lemma}\label{walk}
Suppose two vertex sets have exponent $a>0$ and a bipartite graph has
edge exponent $2a$. If the sums $x+y$ on its edges have exponent at
most $a$, there are subsets of both sides retaining edge exponent $2a$
whose \emph{entire} sumset has exponent $a$.
\end{lemma}
\begin{proof}
Pad the parts with isolated vertices to size $N_0=L^{a+o(1)}$. Delete
edges at left vertices of degree below half the original average.
The remaining density $\gamma=L^{-o(1)}$ leaves all positive left
degrees at least $\gamma N_0/2$. For a uniformly chosen right vertex
its neighbourhood $U$ has size at least $\gamma N_0/2$ with probability
at least $\gamma/2$. Call an ordered left pair bad if it has fewer
than $\gamma^6N_0/10^6$ common neighbours. The expected number of bad
pairs in $U$ is at most $\gamma^6N_0^2/10^6$. By Markov choose such a
large $U$ with at most $\gamma^5N_0^2/10^5$ bad pairs.

Remove from $U$ any vertex with more than $\gamma|U|/32$ bad partners
there. Fewer than $|U|/4$ are lost by the two bounds on $U$. Keep
right vertices with at least $\gamma|U|/8$ remaining neighbours.
At least $\gamma |U| N_0/4$ edges survive. Between any two selected
opposite endpoints $x,y$ there are at least $\gamma|U|/16$ choices of
a neighbour $x'$ of $y$ good with $x$, then at least
$\gamma^6N_0/10^6$ common neighbours $y'$ counted before filtering the
right vertices. Only the endpoints must survive the filters. Thus
there are $L^{2a+o(1)}$ walks $x,y',x',y$ using original edges.

For fixed endpoints the three edge sums determine the walk. Their
alternating sum is $x+y$. Choose one endpoint pair per distinct sum.
The corresponding triples are disjoint, out of at most $L^{3a+o(1)}$
triples. This gives the upper bound, and translating one selected part
gives the lower bound.
\end{proof}

We also use two sumset estimates. Ruzsa's triangle inequality
$|X-Z|\,|Y|\le |X-Y|\,|Y-Z|$ follows by fixing one representation
$x-z$ per difference and recording $(x-y,y-z)$ for every $y$.
If $|X-X|\le K|X|$, then
\begin{equation}\label{plun}
                    |pX-qX|\le K^{p+q}|X|
\end{equation}
for nonnegative integers $p,q$, with $pX$ denoting repeated addition.
Apply the Pl\"unnecke--Ruzsa inequality \cite[Theorem~1.2]{Petridis}
to $-X,X$ when $p+q>1$. The other cases are immediate for nonempty $X$.

\subsection{Leaves with distinct relay indices}
Take the tree with splits $P,Q,P$ from root to leaves and then project
the root by $Q_r$. Its leaf maps are
\[
                         T_{isj}=Q_rP_iQ_sP_j .
\]
Call a leaf off-diagonal when $s\ne r$. Removing any one such leaf
leaves a sum map of rank $d=n_r$ on each side. Indeed the sum of all
the maps is $Q_r$, and at fixed $s\ne r,j$ we have
$\sum_iQ_rP_iQ_sP_j=0$. Thus the removed image is contained in the
span of the others.

\begin{lemma}\label{double}
There exists one dense $E_*\subseteq E$ such that for every off-diagonal
leaf $T$ in every row, with common one-sided rank $a$,
\[
                  |TE_*|,\ |TE_*-TE_*|=L^{a+o(1)} .
\]
\end{lemma}
\begin{proof}
Start with any dense $E'\subseteq E$ and one such leaf of positive
rank. Rank zero gives the zero pair. Write $x=Tz$ and $y$ for the
sum of the remaining $k-1$ leaves. On the original variables $z$ and
the tuple of other leaves, the relation $x+y\in Q_r E'$ has density
$\rho=L^{-o(1)}$ by Lemma~\ref{tree}. For two independent choices of
each variable, the probability of the relation at all four corners is
at least $\rho^4$, by Cauchy--Schwarz in each variable. Fix a base
corner retaining a dense set of opposite tuples.

If $x_0,y_0$ are the base contributions, the mixed corners put
$x$ in $Q_r E'-y_0$ and $y$ in $Q_r E'-x_0$. Their first entries have exponents $a,d$ by the finite
model, so the pairs do too. Discard $x$ values with fewer than half
the average number of retained original tuples per $x$. At least half
of the tuples remain. Every surviving $x$ has at least
$L^{kM-a-o(1)}/|E'|^{k-1}=L^{M-a-o(1)}$ preimages in $E'$.
By Lemma~\ref{modellemma} the multiplicities of $x$ and $y$ on their
respective variables are at most $L^{M-a+o(1)}$ and
$L^{(k-1)M-d+o(1)}$. Hence there are $L^{a+d+o(1)}$ distinct edges
$(x,y)$.

Partition the $y$ values by their first entry modulo $\im T^H$ in
$\im Q_r^H$. The quotient map on the other leaves has rank $d-a$,
so there are at most $L^{d-a+o(1)}$ parts. In one part the first
entries of $y$ and of the edge sums $x+y$ lie in an affine translate
of the $a$-dimensional direction $\im T^H$, coordinatewise on sequences.
Choose $a$ spatial coordinates injecting this direction. The counts
for these probes on the complementary sum and the total sum are at
most $L^{a+o(1)}$. The mixed corner for $y$ and the sum corner for
$x+y$ give small fibres over these entries. Thus in each part both
the $y$ values and the restricted sums number at most $L^{a+o(1)}$.

Some part has at least $L^{2a-o(1)}$ edges. Apply Lemma~\ref{walk} to
the distinct paired contributions there, obtaining sets $X_0,Y_0$ of
exponent $a$ with sumset of exponent $a$. Ruzsa's inequality gives
$|X_0-X_0|\le |X_0+Y_0|^2/|Y_0|$. Pull $X_0$ back to $E'$ under $T$.
The preimage estimates ensure density. Repeat for the finitely many
leaves and rows. Earlier upper bounds persist under restriction, and
the finite model preserves the lower bounds.
\end{proof}

\subsection{Rational combinations of the leaf maps}
For fixed $r$ let $\mathcal T_r$ denote the list of off-diagonal leaf
maps, and put
\[
       A_r=\sum_{T\in\mathcal T_r}TE_* ,\qquad
       u_r=\dim_\F\sum_{T\in\mathcal T_r}\im T^H .
\]
The sum uses independent arguments. Its empty value is $\{0\}$.
Lemma~\ref{tree} gives the same $u_r$ on the other side. We claim
\begin{equation}\label{sum}
        |A_r|,\ |A_r^H|,\ |A_r^B|,\ |A_r-A_r|=L^{u_r+o(1)} .
\end{equation}
Let $\mathcal A=\prod_{T\in\mathcal T_r} TE_*$ and let $f$ add the
entries. Lemma~\ref{double} gives
$|\mathcal A-\mathcal A|\le L^{o(1)}|\mathcal A|$.
By Lemma~\ref{tree} applied to $E_*$, a dense set of off-diagonal
leaf tuples has paired sums of exponent at most $u_r$. Its image
$S_0$ in $\mathcal A$ is dense, since the multiplicity of a product
point is at most $\prod_T L^{M-\rk T^H+o(1)}$.

For $\mathcal B=\mathcal A$ or $\mathcal A-\mathcal A$, choose one
preimage $a_y\in\mathcal B$ per $y\in f(\mathcal B)$. The data
$(a_y-s,f(s))$ determine $y$, hence $a_y$ and then $s$. Thus
\[
       |f(\mathcal B)|\,|S_0|\le |\mathcal B-\mathcal A|\,|f(S_0)|.
\]
By \eqref{plun} the first factor on the right is at most
$L^{o(1)}|\mathcal A|$ in both cases. This proves both upper bounds.
Lemma~\ref{modellemma} gives the projected lower bounds, and translation
gives the difference lower bound. This proves \eqref{sum}.

Every fixed $pA_r-qA_r$ now has exponent at most $u_r$. Any one
fibre over its first entry has at most $L^{o(1)}$ points. Translate
it by one representative of each first entry of $A_r$. The translates
are disjoint and lie in $(p+1)A_r-qA_r$, so \eqref{sum} gives the
bound. The same holds over the second entry.

\par\penalty-300
\begin{corollary}\label{joint}
Consider finitely many outputs, each a rational linear combination
of off-diagonal leaf maps from one row applied to variables in $V$.
Rows may differ between outputs and variables may repeat anywhere.
With the same coefficients and variable identifications, the joint
linear maps on the two sides have equal rank.
\end{corollary}
\begin{proof}
Let the variables range independently in $E_*$, one per distinct
argument. In each output clear denominators. Every individual $TE_*$
lies in a translate of $A_r$ by fixing the other terms. Thus the output
lies, up to a translation and nonzero scaling, in a fixed sum and
difference of $A_r$. Its fibres over either entry are small, even
when variables repeat. Multiply the fibre bounds across outputs.
The two projected joint images must have equal exponents, which are
their ranks by Lemma~\ref{modellemma}.
\end{proof}

\section{Eliminating the private quotients}\label{private}
Fix $A=H$ or $B$ and for this section write $Q_s=Q_s^A$. Define
\[
 D_{ri}=W_r\Big/\sum_{j\ne i}A_{rj}V_j,\qquad
 p_{ri}:V_i\to D_{ri}
\]
by composing $A_{ri}$ with the quotient map. Only source $i$ affects
this quotient. Its dimension is the same for both arrays by the
single-split case of Lemma~\ref{tree}. The map from $W_r$ to
$\bigoplus_i D_{ri}$ is onto, since each $A_{ri}V_i$ covers its own
quotient and vanishes in the others. Composing all row quotients with
the invertible $A$ gives a surjection, so each
$V_i\to\bigoplus_r D_{ri}$ is onto as well.

Identify $P_iV$ with $V_i$. We have
\begin{equation}\label{privateid}
 p_{ri}P_iQ_s=\mathbf1_{r=s}p_{ri}P_i,\qquad
 U_i:=\bigcap_r\ker p_{ri}=\sum_{s,\,j\ne i}\im P_iQ_sP_j .
\end{equation}
The first identity follows because $p_{ri}P_i$ is a quotient of the
$r$th row of $A$. It implies that the sum on the right lies in $U_i$.
Conversely, let a functional $\ell$ on $V_i$ annihilate the sum.
Then $\ell P_iQ_s$ factors through the $s$th row of $A$ and vanishes
on every other source $V_j$, $j\ne i$. Its row functional therefore
descends to $D_{si}$. Summing over $s$ shows that $\ell$ annihilates
$U_i$. This proves the second identity by duality.

Project the output of $A[C]$ to the copied private quotients by a map
$\Pi$. Joint surjectivity at each input gives
\[
 \rk A[C]=\sum_{r,i}\dim D_{ri}\,\rk C_{ri}
                      +\rk\big(A[C]\big|_{\ker(\Pi A[C])}\big).
\]
Indeed the sum is $\rk(\Pi A[C])$, and the second image is precisely
$\im A[C]\cap\ker\Pi$. It remains to compare the second terms.

At input $i$ the tuples in this kernel are those with copied
$p_{si}$-values in $\ker C_{si}\otimes D_{si}$ for every $s$.
Use independent variables $z\in V$ for the following generators,
with a separate variable for each choice of indices and basis vector.
\begin{align*}
 &e\otimes P_iQ_sP_j z
     &&\text{for standard copy vectors $e$, all $s$ and $j\ne i$},\\
 &v\otimes P_iQ_sP_j z
     &&\text{for $v$ in a rational basis of $\ker C_{si}$, all $s,j$}.
\end{align*}
Rational kernel bases remain bases over $\F$. The first family covers
all copies of $U_i$ by \eqref{privateid}. The second covers the allowed
values in quotient $s$ independently, since $p_{si}P_iQ_s=p_{si}P_i$
is onto and all other quotient values vanish. Thus these generators
give a surjective parametrization of the required domain.

Identify each output $W_r$ with its summand in $V$ by $A^{-1}$. The
second family contributes
\[
                     C_{ri}v\otimes Q_rP_iQ_sP_j z
\]
in row $r$, zero when $r=s$. The first has the same expression with
$e$ in place of $v$. When $r=s$ here we have $i\ne j$, hence
\[
                 Q_rP_iQ_rP_j=-\sum_{s'\ne r}Q_rP_iQ_{s'}P_j
\]
by $P_iP_j=0$. Every output copy is now a rational combination covered
by Corollary~\ref{joint}. The parametrizations use identical formal
coefficients and the same sharing of variables for $H,B$. Their ranks
agree. Adding the private ranks proves \eqref{rank} for the chosen
test. Since the test was arbitrary, this finishes Theorem~\ref{main}.

\section{A finite test for algebraic gains}\label{finite}
Assume the entries lie in a specified number field $K\subset\F$ of
degree $d$ over $\Q$. After the invertibility checks, replace each
scalar in $H,B$ by its rational $d\times d$ multiplication matrix in
one fixed basis of $K$. Denote the arrays by $\widehat H,\widehat B$.

\begin{theorem}\label{algebraic}
For invertible hops over $K$, full throughput holds if and only if
there exist invertible rational matrices $S_r,T_i$ of sizes $dn_r,dm_i$
respectively such that
\begin{equation}\label{iso}
                   S_r\widehat H_{ri}=\widehat B_{ri}T_i
                          \qquad\text{for all }r,i .
\end{equation}
\end{theorem}
\begin{proof}
Rank over $K$ agrees with rank over $\F$ by minors. Restricting scalars
to $\Q$ multiplies every test rank by $d$, since rational mixing
commutes with this restriction. Thus \eqref{iso} implies \eqref{rank}
by applying the changes on every copy.

Conversely regard the rational arrays as representations of the
directed bipartite graph with an arrow from each user to each relay.
A representation assigns vector spaces to vertices and maps to arrows.
A morphism assigns linear maps at vertices commuting with all arrows.
We use the Hom characterization of isomorphism due to Auslander
\cite[Proposition~1.5]{Aus}. See also Forbregd, Nornes and Smal\o{}
\cite{FNS} and the rank criteria of Derksen, Klep, Makam and
Vol\v ci\v c \cite[Theorem~3.1 and Proposition~3.2]{DKMV}. We give
the multiplicity argument to specify the tests used.

For every finite rational representation $Z$ we have
\begin{equation}\label{hom}
       \dim_\Q\Hom(Z,\widehat H)=\dim_\Q\Hom(Z,\widehat B).
\end{equation}
Indeed for target $A$ use the images of user basis vectors as unknown
columns. At each relay choose a basis of the relations among the
incoming vectors $Z_{ri}e$ for those basis vectors $e$. The images
under $A_{ri}$ of the unknown columns must satisfy these relations,
giving a system $A[C]$ depending on $Z$ through $C$. This suffices
to define the relay map on the incoming span. A complement has a free
map to the target relay space, contributing the same dimension for
both targets. The restricted rank equality proves \eqref{hom}.

Split the two targets into indecomposable summands by induction on
total dimension. Choose representatives $T$ of the finitely many
isomorphism classes occurring. The nonunits of $\End(T)$ form an ideal
$J_T$. Indeed eventual kernel and image split $T$ for every endomorphism,
so a nonunit is nilpotent. Composition on either side preserves
noninvertibility in finite dimension. If two nonunits summed to a
unit, multiplication by its inverse would express the identity as the
sum of two nilpotents, impossible since one minus a nilpotent is invertible.

For each $T$ make $g:T\to Y$ with one component per basis vector of
$\Hom(T,T')$ for each other representative $T'$, and one per basis
vector of $J_T$ with target $T$. Take the cokernel $Z$ vertex by vertex.
The map $\Hom(Y,A)\to\Hom(T,A)$ given by composition with $g$ has
kernel $\Hom(Z,A)$. On each copy of $T'$ its image is all maps by
construction. On each copy of $T$ the image is $J_T$, since an
invertible composite through a different indecomposable would split
off a copy of $T$ there. Consequently
\[
 \dim\Hom(T,A)-\dim\Hom(Y,A)+\dim\Hom(Z,A)
       =\operatorname{mult}_T(A)\dim(\End(T)/J_T).
\]
The last factor is positive. Equation~\eqref{hom} therefore gives equal
multiplicities, hence an isomorphism, exactly \eqref{iso}.
\end{proof}

\topic{Decision and transmission}
Solve \eqref{iso} as a homogeneous rational system ignoring invertibility.
In basis parameters of the solution space form the product of all
block determinants. Its degree is at most $2dM$. An invertible family
exists exactly when this polynomial is nonzero. Testing the grid
$\{0,\ldots,2dM\}$ in each parameter suffices by successive univariate
interpolation. For rational gains take $d=1$. No efficiency claim is
needed.

For a direct protocol take independent digits of side $D_0$ in the field
basis at each source. Apply $S_r$ in rational coordinates to the exact
relay observation. Equation~\eqref{iso} makes the result $B$ applied
to the $T_i$-transformed source symbols. Each destination inverts its
own $T_i$. Every observed scalar costs at most $d\log D_0+O(1)$ by
clearing denominators, and source $i$ delivers $dm_i\log D_0$ bits per
batch. The pipeline of Section~\ref{suff} and Theorem~\ref{causal}
give the claimed endpoint. These changes of coordinates need only
be $\Q$-linear, even when $K$ is a proper extension of $\Q$.

\section{Scalar links and polynomial identities}\label{scalar}
When every port has dimension one there are equally many users and
relays, say $K$. Draw an edge $i$--$r$ for each nonzero entry of $H$.
For two arrays of this support choose a common spanning forest. Scale
rows and columns of each array separately by nonzero factors to make
all forest entries one, proceeding from a root in each tree.

\begin{theorem}\label{scalarthm}
Full throughput holds exactly when the hops are invertible, $H$ and
$B=G^{-1}$ have the same support, and on each component the ordered
nonzero normalized entries $h=(h_{ri})$ and $b=(b_{ri})$ satisfy
\[
                p(h)=0\quad\Longleftrightarrow\quad p(b)=0
                \qquad\text{for every rational polynomial }p.
\]
Equivalently the last condition requires an isomorphism
$\Q(h)\to\Q(b)$ taking each $h_{ri}$ to $b_{ri}$ on its component.
Different components need not use the same isomorphism.
\end{theorem}
\begin{proof}
The equivalence follows by taking the quotient of the polynomial
ring by the common evaluation kernel, then passing to fractions.
Row and column scalings preserve all copied ranks. Each minor within
a component of a normalized test is a rational polynomial in its
entries. Thus the stated condition gives equal ranks component by
component, proving sufficiency by Theorem~\ref{main}.

For necessity invertibility and equal support follow from
Theorem~\ref{main} by testing one position at a time. Use the sets of
Lemma~\ref{modellemma}. Write $Z_i=P_i E$, suppressing zero coordinates.
These label sets have exponent one, with fibres over each entry at most
$L^{o(1)}$. A dense subset of $\prod_i Z_i$ consists of the joint
labels in $E$. On it the row sums of the paired labels with coefficients
$\operatorname{diag}(H_{ri},B_{ri})$ have exponent one, being isomorphic
to $Q_rE$. Rescale the two label coordinates inversely to their
respective column scalings and rescale row sums by their row scalings.
The counts persist with coefficients $M_{ri}=\operatorname{diag}(h_{ri},b_{ri})$
on the common support.

\topic{Full pair sums}
There are subsets $C_i\subseteq Z_i$ of exponent one such that whenever
distinct columns $i,j$ meet row $r$,
\begin{equation}\label{pairs}
                     |M_{ri}C_i+M_{rj}C_j|\le L^{1+o(1)} .
\end{equation}
To see this, take two independent uniform tuples from the product of
label sets. If the joint labels have density $\rho$, the probability
that all $2^K$ mixed corners belong to the joint labels is at least
$\rho^{2^K}$. Duplicate one coordinate at a time, conditioning on the
others and using the mean-square inequality. Fix a base tuple retaining
a dense set of opposite tuples. On these tuples every two-column
partial sum has exponent at most one by fixing all other coordinates
at the base.

Process each row and incident pair successively. In the current dense
set of tuples, discard pairs with fewer than half the average number of
completions over all pairs in $Z_i\times Z_j$. At least half the tuples
remain, and each surviving pair has at least $L^{K-2-o(1)}$ completions.
Map the two vertex sets by the invertible $M_{ri},M_{rj}$. The graph
has edge exponent two and restricted sum exponent at most one.
Lemma~\ref{walk} selects subsets satisfying \eqref{pairs} and retaining
edge exponent two. Restrict the tuples accordingly. The completion
bound preserves density and all earlier sum bounds persist. Finally
take the coordinate projections of the surviving tuples. This proves
\eqref{pairs}.

\topic{Propagation along a tree}
Use independent uniform labels on $C_i$ and set $\lambda=\log L$.
For laws of entropy $\lambda+o(\lambda)$ write $X\sim Y$ if independent
representatives have $\ent(X-Y)=\lambda+o(\lambda)$. We recall the
elementary entropy estimates behind this argument, in the setting of
additive entropy inequalities \cite{Tao}. For independent $X,Y,Z$,
\[
              \ent(X-Z)+\ent(Y)\le\ent(X-Y)+\ent(Y-Z).
\]
Indeed the two differences determine $X-Z$ and, given $X,Z$, still
carry $\ent(Y)$ bits. This proves transitivity. If $X\sim Y$, independent
copies $X_1,X_2$ also satisfy
\[
 \ent(X_1+X_2)\le\ent(X_1-Y+X_2)
                    \le 2\ent(X-Y)-\ent(Y).
\]
The second inequality follows by data processing of the information
about $X_2$ through $X_2-Y$. Thus $X\sim -X$, and signs can be
switched in any such relation by transitivity and symmetry. The
same conclusion follows starting with a small sum, by replacing $Y$
by $-Y$.

In a component with at least two columns, two columns meeting through
forest edges have equivalent labels by \eqref{pairs}. These adjacencies
connect all columns of the tree. Each nonforest edge shares its row
with a forest edge. Its map applied to its label is therefore equivalent
to a tree label. Since invertible maps preserve the relation, for one
representative $Z$ and independent copy $Z'$ every edge map $M$ satisfies
\begin{equation}\label{admissible}
                      \ent(Z+MZ')=\lambda+o(\lambda).
\end{equation}

\topic{Polynomial closure}
The identity and its negative satisfy \eqref{admissible}. For maps
$P,Q$ satisfying it, take independent copies $Z_1,Z_2,Z'$.
The pair $(Z_1+PZ',Z_2+QZ')$ has $o(\lambda)$ mutual information
with $Z'$ by conditional independence and subadditivity. Its sum or
difference therefore has entropy at most
$\ent(Z_1\pm Z_2)+o(\lambda)=\lambda+o(\lambda)$. Dropping the independent
term $\pm Z_2$ cannot increase entropy, proving closure under $P\pm Q$.
For products use
\[
 \ent(Z_1+PQZ')\le\ent(Z_1+PZ_2+PQZ')
       \le\ent(Z_1+PZ_2)+\ent(Z_2+QZ')-\ent(Z_2),
\]
by data processing through $Z_2+QZ'$ for information about $Z'$.
All lower bounds follow by conditioning on $Z'$. Thus
$\operatorname{diag}(p(h),p(b))$ satisfies \eqref{admissible} for
each integer polynomial $p$.

If just the first diagonal entry vanishes, the first output has
entropy $\lambda+o(\lambda)$ by the small fibres of $Z$. Even given
all of $Z$ the second has entropy $\lambda+o(\lambda)$ from the
independent copy. This contradicts \eqref{admissible}. Interchanging
entries excludes the other case. Clear denominators for rational
polynomials. With only one column all normalized gains are one.
This proves necessity for every choice of forest.
\end{proof}

\topic{Direct scalar construction}
The field map also gives a direct transmission scheme. Write the normalized
matrices as $H'=D H E$ and $B'=F B J$ with diagonal factors. On each
component take successive monomial spans in its entries of $H'$ of
dimensions $q$ and $q'\le(1+\eps)q$, as in Section~\ref{suff}. In the
first space form each $x_i$ with independent uniform integer digits of
side $D_0$. Send $Ex$ and multiply the observations by $D$. At its own
coordinate each relay applies the component isomorphism $\phi$ to
$H'x$. This gives $B'\phi(x)$. Transmitting $F^{-1}B'\phi(x)$ gives
$J\phi(x)$ at the destinations, so each recovers its digits.
Choose $D_0$ separately in each component so $q\log D_0=L+O(1)$ for
a common large $L$. Both hops cost at most $(1+\eps)L+O(1)$ per scalar
by denominator clearing, since $\phi$ takes a rational basis to a
rational basis. Pipelining gives one degree per user in the limit.

For the fully supported two-user example of Section~\ref{intro}, take
the three edges other than $(2,2)$ as the tree. The sole remaining
normalized gain is the cross ratio. Its evaluation kernel is zero for
a transcendental number and generated by the minimal polynomial for
an algebraic number. This gives the stated dichotomy.

\end{document}